\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[letterpaper,top=1.06in,bottom=1.05in,inner=1.10in,outer=1.10in,headheight=15pt,headsep=19pt,footskip=31pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathpazo}
\usepackage[scaled=.88]{helvet}
\usepackage{microtype,enumitem,booktabs,array,xcolor,fancyhdr}
\definecolor{navy}{HTML}{142F45}
\definecolor{sea}{HTML}{006269}
\usepackage[unicode=true,colorlinks=true,urlcolor=sea,citecolor=sea,linkcolor=sea,
  pdftitle={Mixed Mumford-Tate comparison at every prime from affine monodromy over Q},
  pdfauthor={Sayed Barez},pdfsubject={Arithmetic geometry and mixed motives},
  pdfkeywords={Mixed Nori motives, Mumford-Tate groups, algebraic monodromy, Hilbert irreducibility}]{hyperref}
\setlist[enumerate]{leftmargin=2em,itemsep=2pt,topsep=4pt,label=\textup{(\roman*)}}
\newtheorem{main}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[thm]{Example}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Ql}{\mathbb Q_\ell}
\newcommand{\Zl}{\mathbb Z_\ell}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\HB}{H_{\mathrm B}}
\newcommand{\gal}[1]{\Gamma_{#1}}
\newcommand{\aff}{\textup{(Aff)}}
\newcommand{\MM}{\mathrm{MM}}
\newcommand{\Hd}{\operatorname{Hdg}}
\newcommand{\MT}{\operatorname{MT}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\baseurl}{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/}
\newcommand{\leanref}[2]{\href{\baseurl lean/OAI/NumberTheory/Transcendence/#1}{#2}}
\newcommand{\mtref}[2]{\leanref{MumfordTate/#1}{#2}}
\newcommand{\wangref}[2]{\href{https://github.com/whyqqe/odd-prime-comparison/blob/03ebb15c538db8bf2e821806451ade4952b46f56/MTCUnified.tex\#L#1}{#2}}
\newcommand{\paper}[2]{\href{\baseurl preprints/#1-December-11-2026/paper.pdf}{#2}}
\title{Mixed Mumford--Tate comparison at every prime\\[4pt]from affine monodromy over \(\Q\)}
\author{Sayed Barez}
\date{19 December 2026}
\makeatletter
\renewcommand{\maketitle}{\thispagestyle{plain}\begin{center}
{\LARGE\bfseries\color{navy}\@title\par}\vspace{12pt}
{\large\@author\par}\vspace{5pt}{\small\@date\par}
\end{center}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
We prove a reduction of mixed Mumford--Tate comparison at every prime to a single type of arithmetic monodromy calculation over the rationals. It suffices that, for each smooth equidimensional affine scheme of dimension \(d\) over \(\Q\), the Zariski closures of the Galois images on its degree-\(d\) cohomology have one rational defining ideal in Betti coordinates. We identify the precise form of this input in OpenAI's Lean archive. From this identity, joint Hilbert specialization at \(2\) and one varying prime gives a common rational algebraic group for every mixed Nori motive over a finitely generated subfield of \(\C\). Goel's dyadic comparison identifies its identity component, including the unipotent radical. Adjoining a finite \'etale scheme recovers the component map on individual Galois elements. A single specialization preserving the dyadic algebraic group then preserves all the algebraic groups. We also obtain simultaneous \'etale transport of rational finite-orbit vectors under every automorphism of \(\C\).
\end{abstract}
\noindent{\small\textit{2020 Mathematics Subject Classification.} Primary 14C30, 14C15. Secondary 11F80, 14F20.\par}
\smallskip
\noindent{\small\textit{Keywords.} Mixed Nori motives, Mumford--Tate groups, algebraic monodromy, Hilbert irreducibility.\par}

\section{Introduction}
Let \(K\subset\C\) be finitely generated over \(\Q\), with its specified embedding. For \(M\) in the category \(\MM(K)\) of rational mixed Nori motives, put
\[
 V_M=\HB(M),\qquad \gal K=\Gal(\overline K/K),\qquad
 G_\ell(M)=\overline{\rho_{M,\ell}(\gal K)}^{\,\mathrm{Zar}}
           \ \subset\ \GL(V_M)_{\Ql}.
\]
Here \(\overline K\) is the algebraic closure of \(K\) in \(\C\). We transport the \'etale representation to \(V_M\otimes\Ql\) by Betti--\'etale comparison. We keep the Tate coordinate explicit, writing
\[
 M^+=M\oplus\Q(1),\qquad \MT^+(M)=\MT(\HB(M^+)).
\]
The latter group is the Tannakian group of the mixed Hodge structure, acting on its underlying rational vector space.

Goel's Theorem~A at \(2\) gives \(G_2(M^+)^\circ=\MT^+(M)_{\Q_2}\) for this embedding \cite{Goel}. The central question here is how to transfer an equality at one prime to all the others without comparing the local Hodge filtrations anew. The decisive datum is the ideal of the \emph{full} algebraic monodromy group in a common rational basis. This datum can be tested over \(\Q\).

\subsection{The affine test}
For a finite-dimensional rational vector space \(V\), write \(R_V=\Q[\GL(V)]\). In a basis one may use two matrices of variables \(X,Y\) subject to \(XY=YX=1\). For an action \(\rho_\ell\) on \(V\otimes\Ql\) let
\[
 I_\ell(V)=\{f\in R_V\otimes\Ql:\ f(\rho_\ell(\gamma))=0
                         \text{ for all }\gamma\}.
\]
We say that the actions have a \emph{common rational group} if there is a closed subgroup \(H\subset\GL(V)\) over \(\Q\) whose extension to \(\Ql\) is the Zariski closure at every \(\ell\). Equivalently, \(I_\ell(V)=I\otimes\Ql\) for one rational ideal \(I\subset R_V\). The group identities descend from any one prime by faithful flatness. This also proves uniqueness.

\medskip
\noindent\textbf{Affine monodromy assertion \aff.}
For every smooth equidimensional affine scheme \(X/\Q\) of finite type and dimension \(d\), there is an ideal \(I_X\subset R_{V_X}\), where \(V_X=H^d(X(\C),\Q)\), such that
\begin{equation}\label{affine}
 I_\ell(V_X)=I_X\otimes_\Q\Ql \qquad \text{for every prime }\ell .
\end{equation}
Disconnected schemes are allowed. The cohomology is ordinary cohomology, with no Tate twist. Section~\ref{sec:input} specifies the geometric reading of the archive assertion used for \eqref{affine}.

\begin{main}[Affine criterion]\label{thm:main}
Assertion \aff\ is equivalent to the existence of a common rational group \(H_M\subset\GL(V_M)\) for every \(K\) and \(M\) as above. Whenever these groups exist, their component groups are constant over \(\Q\). For each \(M\) a single continuous quotient
\[
                 \delta_M:\gal K\twoheadrightarrow D_M
\]
to a finite group induces the map on components at every prime under an identification \(\pi_0(H_M)\simeq (D_M)_{\Q}\).
\end{main}

\begin{main}[Mixed comparison]\label{thm:mt}
The affine identity \eqref{affine} together with the dyadic case of \cite[Theorem~A]{Goel} gives, for every mixed Nori motive \(M/K\),
\begin{equation}\label{main}
 G_\ell(M^+)=(H_{M^+})_{\Ql},\qquad
 H_{M^+}^{\circ}=\MT^+(M),\qquad
 G_\ell(M^+)^\circ=\MT^+(M)_{\Ql}
 \quad(\ell\text{ prime}).
\end{equation}
In particular \(R_u(G_\ell(M^+)^\circ)=R_u(\MT^+(M))_{\Ql}\).
\end{main}

The first theorem has no Hodge-theoretic premise. In the second, the dyadic result enters only after the rational group has been constructed. This order separates a question about the specified complex embedding from a question about change of coefficient field.

\begin{main}[Transport]\label{thm:transport}
Under \aff, a rational Betti vector of \(M\) with finite Galois orbit at one prime has, for every \(\sigma\in\Aut(\C)\), one rational vector in \(\HB(M^\sigma)\) giving its \'etale transport at every prime. For a Hodge vector, the dyadic cases of \cite[Theorems~A and B]{Goel} identify this vector with the Hodge class obtained by de Rham conjugation.
\end{main}

\subsection{Relation to prior work}
Jossen treats the passage from abelian varieties to \(1\)-motives \cite{Jossen}. OpenAI's manuscript on abelian varieties gives the comparison for \(1\)-motives over finitely generated fields in Corollary~9.3 \cite{OAab}. Our use of OpenAI's work for higher mixed cohomology is through a distinct internal theorem in the source archive \cite{Archive}.

For smooth projective lists, Wang already uses simultaneous specialization, rational descent from \(2\), and one point preserving all algebraic groups \cite{Wang}. See the \wangref{5137-L5166}{specialization argument} and the \wangref{5259-L5299}{one-point corollary}. Goel's argument for mixed motives uses a Hilbert point at a given prime and proves persistence of Hodge classes at the chosen embedding \cite[\S6]{Goel}. It builds on the arithmetic comparison results of \cite{OAmon,OAzp}. The odd-prime statements in \cite[Table~1]{Goel} involve additional local assertions. We use only the dyadic statements of that paper.

We work with the full defining ideal from the outset. A finite disjoint union realizes the required list inside a single degree. We then descend the component map by adjoining a permutation representation. The resulting proof of Theorem~\ref{thm:transport} uses the action of a component on a coset of a rational subspace, so it also applies to quotients for which a given invariant vector has no invariant lift.

\section{The exact affine input}\label{sec:input}

We record the source of \eqref{affine} separately from its consequences. All source links in this section refer to the revision of \cite{Archive} specified in the bibliography. The geometric identification used here is that the singleton system of a smooth affine scheme realizes its singular cohomology with its usual Betti--\'etale comparison and Galois pullback. The following description fixes the maps involved in that identification.

\subsection{The ideal over the coefficient field}
Start with \leanref{Proofs/PeriodComparison.lean\#L551-L561}{\texttt{G.ComparisonTheorem.assembled}} in the archive.
The target, \mtref{G/ComparisonTheorem.lean\#L20-L40}{\texttt{ComparisonTheorem}}, has a field \texttt{conclusions} for each geometric system \(U\).
Its \texttt{native} projection supplies the identity
\mtref{G/NativeDefs.lean\#L59-L63}{\texttt{NativeResults.monodromy}}, which we now spell out. Write \(n\) for the basis index set,
\(P_F=F[X_{ij},Y_{ij}]_{i,j\in n}\) for the polynomial ring and
\(e(g)=(g,g^{-1})\). Set
\[
 J_U=\{f\in P_\Q:\ f(e(g))=0\ \text{for every }g\in U.\mathrm{group}\}.
\]
For every prime \(\ell\) and \(f\in P_{\Ql}\) the assertion is
\begin{equation}\label{native}
 \bigl(\forall\gamma,\ f(e(U.\mathrm{rhoAdic}_\ell(\gamma)))=0\bigr)
                    \quad\Longleftrightarrow\quad f\in J_U P_{\Ql}.
\end{equation}
The coordinate and ideal definitions are
\leanref{Groups/Group/Relations.lean\#L25-L28}{\texttt{glEntries}} and
\leanref{Groups/Group/Relations.lean\#L50-L60}{\texttt{GLRelations}}.
The same \(J_U\) occurs for all \(\ell\). The cofinite quantifier in the separate Frobenius assertion does not occur in \eqref{native}. No purity or semisimplicity assumption appears there.

\subsection{Specialization of the source statement to a scheme}
Take the embedded field \(\Q\), the singleton cell on \(X\), and degree \(d\). The \mtref{Realization/Frames.lean\#L53-L66}{frame existence statement} supplies Betti and de Rham bases. The \mtref{Realization/Actual.lean\#L85-L118}{\texttt{applicability.cell}} assertion gives geometricity for these frames, so the quantifier \mtref{G/BaseDefs.lean\#L29-L31}{\texttt{AllSys}} applies. We use just the Betti basis and the following comparisons.
\begin{enumerate}
\item The singleton Betti realization uses
\leanref{Geo/Betti/Wrapper.lean\#L29-L36}{ordinary cohomology} of the
\leanref{Geo/Betti/Basic.lean\#L303-L312}{singular cochain complex}.
The finite coefficient groups on the other side come from
\leanref{Deep/Et/Cohom.lean\#L50-L68}{derived sections of the constant sheaf}
on the \leanref{Deep/Et/Site.lean\#L27-L55}{small \'etale site}.
The \leanref{Deep/Et/Adic.lean\#L594-L622}{inverse system} uses
\(\Z/\ell^m\Z\) and coefficient reduction. Its limit is rationalized.
\item Over \(\overline\Q\subset\C\), the finite coefficient comparison is induced by
\leanref{Deep/Artin/EB.lean\#L54-L91}{analytification and comparison with singular cochains}. For an integral Betti class \(b\), the inverse comparison is characterized by the requirement that its level \(m\) image correspond to \(b\bmod\ell^m\) for every \(m\). This is
\leanref{Deep/Artin/BET.lean\#L35-L58}{\texttt{BETZRel}}.
The \leanref{Deep/Artin/BET.lean\#L76-L88}{\texttt{ArtinKit}} assertions of bijectivity, compatibility and scalar extension are
\leanref{Proofs/GeometricPeriodFields.lean\#L692-L709}{assembled in the archive}. These assertions fix the comparison even where the definitions use a default value in the absence of an existence proof.
\item The lift of a basis element is the
\mtref{Realization/EtTrans.lean\#L29-L49}{pullback followed by this comparison} on the \mtref{Realization/EtTrans.lean\#L60-L66}{geometric fibre}.
For the \leanref{Arith/Galois.lean\#L83-L114}{absolute Galois group of \(\Q\)},
\mtref{Realization/Actual.lean\#L27-L54}{\texttt{ActualCell.action}} expresses its geometric pullbacks in that lifted basis. This is the matrix in \eqref{native}.
\end{enumerate}
With these identifications, \(J_U\) contains \(XY-1\) and \(YX-1\) entry by entry. Passing to the quotient \(R_{V_X}\) in \eqref{native} gives exactly \eqref{affine}. A change of rational basis conjugates all the ideals by the same change of coordinates.

\begin{rem}[Scope of the citation]\label{rem:scope}
The source used for \aff\ is the internal declaration above with the stated geometric interpretation. The \href{\baseurl lean/docs/382.md\#scope}{catalogue of selected Comparator statements} does not certify this interpretation or list mixed Mumford--Tate comparison as a target. The argument here gives a mathematical reduction. It includes no independent kernel replay of the archive. Sections~\ref{sec:packing}--\ref{sec:transport} use only the explicit identity \eqref{affine} from this section.
\end{rem}

\section{One affine scheme suffices}\label{sec:packing}

We use three elementary facts about linear algebraic groups in characteristic zero.
First, rational closed subgroups in a fixed representation are equal once they agree over one extension field. Indeed, extension followed by contraction recovers their defining ideals. Second, a rational subspace stable under one Zariski-dense local image is stable under the common group, since its stabilizer is rational and closed. Third, under a rational representation of an algebraic group the image is closed, is preserved by scalar extension, and is the Zariski closure of the image of any dense subgroup. For the last assertion one may compute the defining ideal as the kernel on coordinate rings. The image of the identity component is the identity component of the image, since it is connected, closed and of finite index.

\begin{lem}[A single cohomological degree]\label{lem:degree}
Assume \aff. Every finite sum of Tate twists of \(H^{d_i}(X_i)\), for \(X_i/\Q\) smooth affine of pure dimension \(d_i\), has a common rational group. One may include the Tate line and any finite permutation representation coming from a finite \'etale \(\Q\)-scheme.
\end{lem}
\begin{proof}
First include the finite \'etale schemes among the \(X_i\) in degree zero. Choose \(D\geq\max(2,d_1,\ldots,d_m)\). Let
\[
 B=(\PP^1\times\PP^1)\setminus\Delta .
\]
The diagonal is ample, so \(B\) is affine. The Gysin sequence identifies \(H^2(B)\) with the quotient of \(\Q(-1)^2\) by the diagonal line, since \(H^1(\Delta)=0\). Thus \(H^2(B)=\Q(-1)\) in Betti and \'etale realizations compatibly. Form the smooth affine scheme of pure dimension \(D\)
\[
 Z=\coprod_i (X_i\times\Gm^{D-d_i})\
       \amalg\ \Gm^D\ \amalg\ (B\times\Gm^{D-2}).
\]
By affine vanishing and K\"unneth its degree-\(D\) cohomology is
\begin{equation}\label{pad}
 \bigoplus_i H^{d_i}(X_i)(d_i-D)
                  \ \oplus\ \Q(-D)\ \oplus\ \Q(1-D).
\end{equation}
All summands are rational and Galois stable. The group from \aff\ for \(Z\) therefore preserves them. Tensoring the last line with the dual of the preceding line recovers \(\Q(1)\). The desired list, with any prescribed twists, is now an algebraic representation of that group. Take its image. The two consecutive Tate exponents recover the cyclotomic character itself at every prime.
\end{proof}

\begin{lem}[Keeping the field of constants]\label{lem:constants}
Lemma~\ref{lem:degree} holds over every number field \(k\subset\C\).
\end{lem}
\begin{proof}
View the \(k\)-schemes as \(\Q\)-schemes by composing structure maps with \(\Spec k\to\Spec\Q\). This preserves smoothness, affineness and dimension. Over \(\C\) each becomes the disjoint union of its conjugates indexed by embeddings \(k\hookrightarrow\C\). The Betti summands for this disjoint union are rational. Include \(H^0(\Spec k)\) in the joint representation over \(\Q\), and let \(H\) be its common group from Lemma~\ref{lem:degree}.

The projection to \(H^0(\Spec k)\) has finite permutation image. Let \(H_*\) be the stabilizer of the basis vector corresponding to the specified embedding. It is rational, open and closed in \(H\). Its inverse image in \(\gal\Q\) is precisely \(\gal k\) at each prime. Intersecting a dense subset with an open and closed subgroup gives a dense subset there. Thus the \(\gal k\)-image is dense in \((H_*)_{\Ql}\). The marked summands are stable under \(H_*\) and its image on their sum is the required group.
\end{proof}

\begin{rem}
Simply replacing \(k\) by a larger field can discard components. The permutation factor in the proof keeps track of the actual stabilizer even when \(k/\Q\) is not Galois.
\end{rem}

\section{Specialization at a finite set of primes}\label{sec:spec}

Let \(k\) be the algebraic closure of \(\Q\) in \(K\). It is a number field and \(K/k\) is regular. Consider a finite sum
\begin{equation}\label{list}
 V=\bigoplus_{i=1}^m H^{d_i}(X_i)(b_i)
\end{equation}
over \(K\) of the kind in Lemma~\ref{lem:degree}. We use \(V\) also for its Betti realization. A Tate line can be included using a twisted point. If \(K=k\) we already have the conclusion of Lemma~\ref{lem:constants}. Otherwise choose a smooth geometrically integral \(k\)-variety \(S\) with function field \(K\).

\subsection{One marking at all primes}
Choose smooth projective compactifications with simple normal crossings boundary over \(K\) by resolution in characteristic zero. After shrinking \(S\) we can spread these pairs so that the compactifications and all intersections of boundary components are smooth and proper over \(S\), with relative normal crossings boundary. By spreading out affine presentations of the \(X_i\) and their identifications with the open complements, we may further shrink so that the complements are affine over \(S\) of pure relative dimensions \(d_i\). This keeps the original field of constants. The resulting Betti systems on \(S(\C)\) and lisse \(\Ql\)-sheaves on \(S\) have the stated fibres. For the open varieties this follows by successively removing the boundary divisors, using the Gysin sequences and smooth proper base change on the strata. The construction works on a common open for every \(\ell\), since the same relative pairs serve for all primes in characteristic zero. See \cite[\S6.1]{Goel} and \cite{SGA}.

Write \(x\in S(\C)\) for the geometric generic point determined by the embedding of \(K\). For a closed point \(s\), choose an embedding of its residue field \(k(s)\) into \(\C\) over \(k\), then choose one topological path from \(x\) to that point. It identifies the Betti fibres over \(\Q\). By comparison its induced \'etale path identifies all the local systems compatibly. This common marking is used below. The map \(\gal K\to\pi_1^{\et}(S,x)\) is surjective because a connected finite \'etale cover of the normal integral base stays connected at the generic point. Thus the image at \(s\) is a subgroup of the generic image in these coordinates.

\begin{lem}[Joint specialization]\label{lem:hit}
For a finite set \(\Sigma\) of primes there is a Zariski-dense set of closed points \(s\) of bounded degree over \(k\) at which the joint compact image on the systems for \(\Sigma\) is the full generic joint image. The degree bound can be chosen independently of the finite set.
\end{lem}

\begin{proof}
This is the finite-prime argument of Wang \cite[\S12]{Wang} and the single-prime argument of Goel \cite[Lemma~6.1]{Goel}. We give the joint version to make the quotient used in the proof precise.

Let \(\Pi=\pi_1^{\et}(S,x)\) and let \(C\) be its compact image in the product at \(\Sigma\). For each \(p\in\Sigma\) choose a stable \(\Z_p\)-lattice, let \(C_p\) be the projection of \(C\), and let \(U_p\) be the kernel in \(C_p\) of reduction modulo \(p^2\). Each \(U_p\) is a finitely generated pro-\(p\) group, by the finite rank property of compact \(p\)-adic linear groups \cite[Chs.~1, 3, 5]{DDMS}. The open normal subgroup
\[
                    U=C\cap\prod_{p\in\Sigma} U_p
\]
is a direct product of its projections \(U'_p\). Indeed a closed subgroup of a product of pro-\(p\) groups for distinct primes contains every primary component of each of its elements. This follows by taking powers with exponents tending to \(1\) in one \(\Z_p\) and to \(0\) in all the others.

Each \(U'_p\) is again of finite rank. Set \(N=\prod_p\Phi(U'_p)\), where \(\Phi\) denotes the Frattini subgroup. Each Frattini subgroup is open and characteristic in its factor. Conjugation by \(C\) preserves each coordinate factor of \(U\), so \(N\) is open and normal in \(C\). If a closed subgroup \(D\subset C\) maps onto \(C/N\), we have
\((D\cap U)N=U\). Projection to each factor and the pro-\(p\) Frattini property give surjectivity onto \(U'_p\). The same primary decomposition applied to \(D\cap U\) gives \(U\subset D\), hence \(D=C\).

Take the connected finite \'etale Galois cover \(T\to S\) corresponding to \(C/N\). Fix once and for all a finite \'etale surjection from a nonempty open \(S_0\subset S\) to an open \(W\subset\A_k^{\dim S}\), by Noether normalization and shrinking. Write \(b\) for its degree. Apply Hilbert irreducibility over the number field \(k\) to the connected composite
\[
                T\times_S S_0\longrightarrow S_0\longrightarrow W .
\]
It gives a Zariski-dense set of \(w\in W(k)\) with connected fibre \cite[Ch.~3]{Serre}. The cover may contain a constant extension. For each such \(w\), the fibre of \(S_0\) is a single closed point \(s\) of degree \(b\). Its fibre in \(T\) is connected, so the image of \(\gal{k(s)}\) in \(C/N\) is transitive on the regular set and therefore surjective. The compact image at \(s\) equals \(C\). The points \(s\) are dense since a proper closed subset of \(S_0\) has proper closed image under the finite map to \(W\).
\end{proof}

\begin{prop}[Descent through one reference prime]\label{prop:reference}
Suppose every number-field fibre of \eqref{list} has a common rational group. Then the generic fibre has one. For any prime \(q\), every marked closed point with \(G_q(V_s)=G_q(V_x)\) satisfies \(G_\ell(V_s)=G_\ell(V_x)\) for all \(\ell\).
\end{prop}
\begin{proof}
For each \(\ell\) choose \(s_\ell\) using Lemma~\ref{lem:hit} for \(\{q,\ell\}\). In the common Betti marking transport the rational group of \(V_{s_\ell}\) to a subgroup \(H^{(\ell)}\subset\GL(V_x)\). Then
\[
 H^{(\ell)}_{\Q_q}=G_q(V_x),\qquad
 H^{(\ell)}_{\Ql}=G_\ell(V_x).
\]
The first equality makes all \(H^{(\ell)}\) equal over \(\Q\) by contraction of ideals from \(\Q_q\). The second gives the common group \(H\). If another marked point preserves \(G_q\), its rational group also becomes \(H_{\Q_q}\) at \(q\), hence equals \(H\). This proves the last assertion.
\end{proof}

Only the two separate compact image equalities at each chosen point are needed here. Thus one can also take the image of \(\Pi\) in the product of the two single-prime Frattini quotients. Surjectivity onto that image suffices. There is no independence requirement on the two representations.

\section{Mixed motives and the component quotient}\label{sec:component}

\subsection{Passage to subquotients}
By Long and Le Blanc \cite[Lemma~4.1]{LL}, every rational mixed Nori motive over a subfield of \(\C\) is a subquotient of a finite sum as in \eqref{list}. Only their geometric generation lemma is used. Its proof starts with the affine presentations of \cite[Corollary~9.2.25 and Theorem~9.3.4]{HMS}, uses simultaneous suspension for a normal crossings pair, and passes to top degree by affine weak Lefschetz. Smooth schemes with components of different dimensions can first be separated by dimension.

Write \(M=A/B\) with \(B\subset A\subset V\) in \(\MM(K)\). The Betti subspaces \(B_{\mathrm B}\subset A_{\mathrm B}\) are rational, and their extensions to \(\Ql\) are stable under Galois by exactness of realization. By Lemma~\ref{lem:constants} and Proposition~\ref{prop:reference} the ambient sum has a common group \(H_V\) under \aff. Stability descends to \(H_V\) from any one prime. Thus
\begin{equation}\label{quot}
 H_M=\im\bigl(H_V\longrightarrow\GL(A_{\mathrm B}/B_{\mathrm B})\bigr)
\end{equation}
has scalar extensions \(G_\ell(M)\). Uniqueness makes it independent of the presentation. In particular, this step requires neither an extension of \(K\) nor a splitting of the subquotient. Conversely, common rational groups for all motives include \(H^d(X)\) over \(\Q\), which gives \aff.

\subsection{Components on individual elements}
The equality of the groups at different primes does not by itself identify the maps from \(\gal K\) to the component groups. We now use the common group property for one additional direct sum.

\begin{prop}[The graph of the component map]\label{prop:graph}
Let \(M\) have a common group \(H\). Suppose \(M\oplus H^0(\Spec L)\) also has a common group for every finite Galois extension \(L/K\). Then \(\pi_0(H)\) is constant over \(\Q\) and all component maps are induced by one finite quotient of \(\gal K\).
\end{prop}
\begin{proof}
Fix \(q=2\). The image of \(\gal K\) meets every geometric component of \(H_{\Q_q}\). Indeed it is still Zariski dense after scalar extension to \(\overline{\Q}_q\), as seen by expanding coefficients in a \(\Q_q\)-basis of their span. The components are open and closed and each therefore contains a rational point over \(\Q_q\). Consequently \(\pi_0(H)_{\Q_q}\) is split. Let \(D\) be its group of \(\Q_q\)-points. The component map gives a continuous surjection \(\delta:\gal K\to D\), whose kernel cuts out a finite Galois extension \(L/K\).

In Betti coordinates \(H^0(\Spec L)\) has the regular permutation action of \(D\). Use this faithful representation to regard the constant group \(D_\Q\) as a matrix group. Let \(J\) be the common group of the direct sum. Then \(J\subset H\times D_\Q\), as can be checked after extension to \(\Q_q\). At \(q\) the image lies on the graph of the component map \(c_q:H_{\Q_q}\to D_{\Q_q}\). It is dense on this graph since the first projection identifies the graph with \(H_{\Q_q}\). Hence
\[
                 J_{\Q_q}=\operatorname{Graph}(c_q).
\]
The first projection \(J\to H\) is an isomorphism by faithful flatness. Its inverse followed by the second projection defines \(c:H\to D_\Q\). Its kernel is \(H^\circ\) and it is surjective, again by testing over \(\Q_q\). At every prime the two coordinates of every Galois element lie in \(J_{\Ql}\). Therefore
\[
                     c_{\Ql}\bigl(\rho_{M,\ell}(\gamma)\bigr)=\delta(\gamma)
                            \qquad(\gamma\in\gal K).
\]
This proves the claim.
\end{proof}

Applying Proposition~\ref{prop:graph} to \eqref{quot} completes Theorem~\ref{thm:main}. The following two consequences will be useful.

In the next two corollaries let \(H,c,D,\delta,L\) be as in Proposition~\ref{prop:graph} and its proof.

\begin{cor}\label{cor:field}
For a finite extension \(K'/K\) in \(\overline K\), the common group after restriction to \(K'\) is \(c^{-1}(\delta(\gal{K'}))\). It is connected precisely when \(L\subset K'\).
\end{cor}
\begin{proof}
The closure of a finite-index subgroup has the same identity component, since finitely many translates cover the original closure. The components met by the subgroup are exactly the ones listed by its image in \(D\).
\end{proof}

\begin{cor}\label{cor:finite}
For a rational representation \(W\) of \(H\), a vector \(v\in W(\Q)\) has finite orbit at one prime if and only if \(v\in W^{H^\circ}\). Its orbit and the action on it are then rational and the same at all primes.
\end{cor}
\begin{proof}
A finite orbit gives a finite-index stabilizer, so its closure contains the identity component. The converse follows because \(H\) acts on the rational subspace \(W^{H^\circ}\) through \(D_\Q\). Formation of this subspace commutes with extension of scalars by the kernel description of invariants using the coaction.
\end{proof}

\begin{example}[A component visible in degree zero]
Let \(L_0/K\) be quadratic and take \(M=H^0(\Spec L_0)\oplus\Q(1)\).
The two Betti basis vectors of the first summand are permuted, and the last line carries the cyclotomic character. Its image on \(\gal{L_0}\) is infinite at every prime, since the field of constants of \(L_0\) is a number field. Each of the two permutation classes therefore has Zariski-dense image in a copy of \(\Gm\). The group is \((\Z/2\Z)_{\Q}\times\Gm\), and the component map is the quadratic character of \(L_0/K\). Replacing \(K\) by \(L_0\) loses this character while preserving the connected group.
\end{example}

\section{The identity component and one common fibre}\label{sec:mt}

\begin{proof}[Proof of Theorem~\ref{thm:mt}]
Apply Theorem~\ref{thm:main} to \(M^+\). Goel's theorem at \(2\), in the convention including the cyclotomic coordinate, gives
\[
 \bigl(H_{M^+}^\circ\bigr)_{\Q_2}
       =G_2(M^+)^\circ
       =\MT^+(M)_{\Q_2}.
\]
Geometric identity components commute with scalar extension in characteristic zero. The two outer groups are defined over \(\Q\) inside the same \(\GL(V_{M^+})\), so equality descends. Extending at every \(\ell\) gives \eqref{main}. Unipotent radicals commute with extension of perfect fields in characteristic zero.
\end{proof}

It matters that \cite[Theorem~A]{Goel} refers to the specified embedding of \(K\). The generic Mumford--Tate group of a variation is defined using very general complex points. An embedding of the function field gives a point generic over the field of definition, which by itself does not exclude exceptional loci defined over \(\C\). The passage to that embedding in Goel's proof uses \cite[Proposition~6.3 and Remark~6.5]{Goel}. A comparison with the generic group alone would leave this step open.

\begin{cor}[One finite cover]\label{cor:one}
In the setting of Section~\ref{sec:spec}, include \(\Q(1)\) in \(V\). Under the inputs of Theorem~\ref{thm:mt}, there is a connected finite \'etale cover of \(S\) such that every closed point \(s\) with connected fibre in that cover satisfies, in the common marking,
\[
            G_\ell(V_s)=G_\ell(V_x)\quad\text{for every }\ell,\qquad
            \MT(V_s)=\MT(V_x).
\]
The points so obtained include a Zariski-dense set of bounded degree. More generally the conclusions hold whenever \(G_2(V_s)=G_2(V_x)\).
\end{cor}
\begin{proof}
Take the cover in Lemma~\ref{lem:hit} for \(\Sigma=\{2\}\). Connectedness gives equality of the compact dyadic images. Proposition~\ref{prop:reference} needs only equality of the dyadic Zariski closures. Theorem~\ref{thm:mt} at the two points then identifies their Mumford--Tate groups.
\end{proof}

The distinction between the compact and algebraic images is essential. Lemma~\ref{lem:hit} imposes a compact image condition at a prescribed finite set. Corollary~\ref{cor:one} concludes simultaneous equality of algebraic groups without intersecting infinitely many Hilbert sets.

\begin{cor}[Splitting of extensions]\label{cor:split}
Under the same inputs, an exact sequence of mixed Nori motives over \(K\)
\[
                     0\longrightarrow A\longrightarrow E
                       \xrightarrow{u}B\longrightarrow0
\]
splits in rational mixed Hodge structures if and only if it splits in \(\Ql\)-representations of \(\gal K\) for one prime, equivalently for every prime.
\end{cor}
\begin{proof}
Apply Theorem~\ref{thm:mt} to \(A\oplus E\oplus B\). In
\(\Hom(V_B,V_E)\) the Hodge morphisms are the invariants of the Mumford--Tate group. The equation \(u f=1_B\) on this rational subspace is linear, so its solvability can be tested over \(\Ql\). There the subspace consists of the maps fixed by the connected algebraic group. A solution fixed by that group can be averaged over the finite component group to give a Galois-equivariant solution. Conversely any equivariant solution is fixed by the connected group. This is the argument of \cite[Remark~1.1]{Goel} applied at every prime.
\end{proof}

\section{Transport across embeddings}\label{sec:transport}

For \(\sigma\in\Aut(\C)\) let \(M^\sigma\) denote the conjugate motive over \(\sigma K\). In the Betti markings write
\[
 t_{\sigma,\ell}:V_M\otimes\Ql\longrightarrow V_{M^\sigma}\otimes\Ql
\]
for transport of structure in \'etale cohomology. When \(\sigma\) fixes \(K\), Corollary~\ref{cor:finite} already controls this map on rational finite-orbit vectors. To let \(\sigma\) move \(K\), we use an auxiliary base with rational constants and work in its \'etale fundamental groupoid.

\begin{lem}[A rational coset]\label{lem:coset}
Let \(H\subset\GL(W)\) be a rational algebraic group with constant component group. Let \(A\subset B\subset W\) be rational subspaces and \(v\in B\). Suppose \(H^\circ\) preserves \(A,B\) and \(v+A\) setwise. On each geometric component of \(H\) the triple
\[
                         (gA,\ gB,\ gv+gA)
\]
is constant and is defined over \(\Q\).
\end{lem}
\begin{proof}
Two elements in a component differ on the right by an element of \(H^\circ\). Over \(\overline\Q\) the resulting triple is therefore independent of the chosen point in the component. Since the component itself is defined over \(\Q\), every Galois conjugate gives the same triple. Descent for subspaces gives the first two entries, and descent of a vector in their quotient gives the third. This argument does not require a rational point of the component.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:transport}]
Choose a presentation \(M=B/A\) in a sum \(V\) as in \eqref{list} and a Betti lift \(v\in B_{\mathrm B}\) of the given vector \(h\). Below we suppress the Betti subscripts on the flag. Let \(t_1,\dots,t_e\) be a transcendence basis of \(K/\Q\). Put \(F=\Q(t_1,\dots,t_e)\), so \(K/F\) is finite separable. Regard the schemes in \(V\) as schemes over \(F\) by composition of structure maps, keeping their twists. Write \(W\) for this sum over \(F\). Its marked Betti fibre at the inclusion \(F\hookrightarrow\C\) is the direct sum over embeddings of \(K\) extending that inclusion. The chosen summand is \(V\). It contains the rational flag and coset
\[
                             A\subset B,\qquad v+A .
\]

The subgroup \(\gal K\) has finite index in \(\gal F\) and preserves the marked summand and the flag in every \'etale realization. At the prime where \(h\) has finite orbit, a further finite-index subgroup fixes the coset. The stabilizer of the triple is closed and rational. Density and descent imply that \(H_W^\circ\) preserves the triple. Theorem~\ref{thm:main} and Lemma~\ref{lem:coset} now show that for any \(\tau\in\gal F\) the image of the triple under \(\rho_{W,\ell}(\tau)\) is rational and independent of \(\ell\).

Spread \(W\) over a nonempty open \(S\subset\A^e_\Q\) as in Section~\ref{sec:spec}. For \(e=0\) take \(S=\Spec\Q\). The embeddings \(F\hookrightarrow\C\) and \(\sigma|_F\) define points \(x,y\in S(\C)\) over the generic point. The summand at \(y\) specified by \(\sigma|_K\) is the conjugate \(V^\sigma\). As \(S(\C)\) is path connected, choose a topological path \(P:y\to x\), and denote its rational parallel transport by \(P_{\mathrm B}\).

On any finite \'etale cover of \(S\), applying \(\sigma\) to the coordinates of a complex point over \(x\) gives a point over \(y\). This is natural in the cover, hence defines an \'etale path \(a_\sigma:x\to y\). On the lisse systems of our spread its action is the usual \'etale transport of structure, by base change at the two geometric generic points. The loop \(P_{\et}a_\sigma\) lifts to one \(\tau\in\gal F\) by the generic surjection onto \(\pi_1^{\et}(S,x)\). Thus in the Betti markings, on the full auxiliary system,
\begin{equation}\label{loop}
              (P_{\mathrm B}\otimes 1)\,t^W_{\sigma,\ell}
                           =\rho_{W,\ell}(\tau)\qquad\text{for every }\ell .
\end{equation}
No action of \(\sigma\) on topological paths is used.

Apply \eqref{loop} to the triple and undo \(P_{\mathrm B}\). The result is rational and independent of \(\ell\). Its first two entries are \(A^\sigma,B^\sigma\) by functoriality of conjugation on the original motivic subquotient. The last is a rational vector in \(B^\sigma/A^\sigma\) whose localizations are exactly \(t_{\sigma,\ell}h\). It is unique since extension to one coefficient field is faithful.

Finally let \(h\) be a rational Hodge vector. By the dyadic case of \cite[Theorem~A]{Goel}, the connected dyadic group fixes it, so its orbit is finite. Write \(c_M\) for the Betti-to-de Rham comparison over \(\C\). The dyadic case of \cite[Theorem~B]{Goel} gives a rational Hodge vector \(h^\sigma\) with
\[
            c_{M^\sigma}(h^\sigma)=\sigma_{\dR}c_M(h),\qquad
            h^\sigma\otimes1=t_{\sigma,2}(h\otimes1).
\]
Uniqueness identifies it with the vector just constructed. In particular
\[
                    h^\sigma\otimes1=t_{\sigma,\ell}(h\otimes1)
                    \quad\text{for every }\ell .
\]
The argument applies also to a tensor construction, since it is itself a mixed Nori motive.
\end{proof}

\section{An integral consequence for cycles}\label{sec:aj}

The comparison on the entire mixed structure has an integral consequence using the argument of \cite[\S9]{Goel}. We include it to indicate precisely where the extension data enter. This section uses Theorem~\ref{thm:mt} alone among the comparison results above.

\begin{cor}\label{cor:aj}
Under the inputs of Theorem~\ref{thm:mt}, let \(X/K\) be smooth projective and let \(Z_1,\ldots,Z_m\) be codimension-\(r\) cycles over \(K\), \(r\ge1\), whose integral Betti classes vanish. Write
\[
 T_\ell=H^{2r-1}_{\et}(X_{\overline K},\Zl(r))/\mathrm{tors}.
\]
Let \(a:\Z^m\to J^r(X_\C)\) and \(a_\ell:\Zl^m\to H^1_{\mathrm{cont}}(\gal K,T_\ell)\) be the Griffiths and continuous \'etale Abel--Jacobi maps on these columns, the latter followed by the indicated coefficient quotient. Then
\[
                           \ker a_\ell=(\ker a)\otimes_\Z\Zl
                           \qquad\text{for all }\ell .
\]
\end{cor}
\begin{proof}
Let \(Y\) be the union of the supports and \(U=X\setminus Y\). In integral Betti cohomology with twist \(r\), set
\[
 N=\ker\bigl(H^{2r}_Y(X)\to H^{2r}(X)\bigr),\qquad
 T=H^{2r-1}(X)/\mathrm{tors}.
\]
Semipurity gives \(H_Y^{2r-1}(X)=0\), and the supported cycle classes give a column map \(\alpha:\Z^m\to N\). Pull back the localization sequence ending in \(N\) along \(\alpha\) and push out its left term by the quotient to \(T\). The resulting extension and its comparison at \(\ell\) are
\[
 0\to T\to E\xrightarrow{p}\Z^m\to0,\qquad
 0\to T_\ell\to E\otimes\Zl\xrightarrow{p_\ell}\Zl^m\to0 .
\]
The second is identified by comparison with supports. The extension descriptions of the Abel--Jacobi maps give
\begin{equation}\label{latt}
 \ker a=p\bigl(E\cap\Hd(E_\Q)\bigr),\qquad
 \ker a_\ell=p_\ell\bigl((E\otimes\Zl)^{\gal K}\bigr).
\end{equation}
Here \(\Hd\) is the space of rational vectors of Hodge type \((0,0)\), meaning morphisms from the unit mixed Hodge structure. Indeed a column lies in the kernel precisely when it admits an integral lift of the corresponding kind. See \cite[Lemmas~9.2 and 9.4]{Jannsen} and \cite[\S9, Steps 1--2]{Goel}.

Rationally \(E_\Q\) is the subspace of \(H^{2r-1}(U,\Q(r))\oplus\Q^m\) defined by matching the boundary to \(\alpha\). It is a sub-Hodge structure and its corresponding local subspace is Galois stable. Apply Theorem~\ref{thm:mt} to the ambient motive. Intersecting its connected invariants with the matching subspace yields
\[
 (E\otimes\Ql)^{G_\ell^\circ}=\Hd(E_\Q)\otimes\Ql ,
\]
where \(G_\ell\) refers to the augmented ambient group. This space is stable under Galois by normality. Projection to the trivial column space is injective on it since \(T_\Q\) has weight \(-1\). Thus the whole Galois group acts trivially on it. The lattice \(E\cap\Hd(E_\Q)\) is saturated in \(E\), so its \(\ell\)-adic completion is precisely the intersection with \(E\otimes\Zl\). Applying \(p_\ell\) and using flatness in \eqref{latt} proves the assertion. Only the intersection before projection needs to be saturated.
\end{proof}

The argument uses the mixed extension inside the cohomology of \(U\). Its associated graded object would forget the column extensions that determine the two kernels.

\medskip
\noindent\textbf{Provenance.} OpenAI's ChatGPT and Codex generated the manuscript text and contributed to the mathematics, source tracing and internal review under the author's direction. The source references in Section~\ref{sec:input} describe the external formal material used in the argument.

\clearpage
\phantomsection\pdfbookmark[1]{References}{refs}


\begin{thebibliography}{99}
\small
\bibitem{DDMS}
J.\,D. Dixon, M.\,P.\,F. du Sautoy, A. Mann and D. Segal,
\emph{Analytic Pro-\(p\) Groups}, 2nd ed., Cambridge Studies in Advanced Mathematics 61, Cambridge University Press, 1999.

\bibitem{Goel}
D. Goel,
\href{https://hexagonmath.org/2612.04102v1}{\emph{The Mumford--Tate conjecture holds at the prime \(2\) for mixed motives}},
Hexagon 2612.04102v1, 18 December 2026.
\href{https://doi.org/10.5281/zenodo.25394385}{doi:10.5281/zenodo.25394385}.

\bibitem{HMS}
A. Huber and S. M\"uller-Stach,
\emph{Periods and Nori Motives}, Ergebnisse der Mathematik und ihrer Grenzgebiete, 3rd series, vol.~65, Springer, 2017.

\bibitem{Jannsen}
U. Jannsen, \emph{Mixed Motives and Algebraic \(K\)-Theory},
Lecture Notes in Mathematics 1400, Springer, 1990.

\bibitem{Jossen}
P. Jossen, On the Mumford--Tate conjecture for 1-motives,
\emph{Invent. Math.} \textbf{195} (2014), 393--439.

\bibitem{LL}
C.\,D. Long and A.-A. Le Blanc,
\href{https://hexagonmath.org/2612.01663v1}{\emph{A relative Grothendieck--Andr\'e period theorem for arbitrary mixed Nori motives}},
Hexagon 2612.01663v1, December 2026. Lemma~4.1, p.~7.

\bibitem{Archive}
OpenAI, \emph{Arithmetic tensor geometry, periods and transcendence},
\href{\baseurl lean/docs/382.md}{family 382} in
\href{https://github.com/openai/math/tree/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Transcendence}{\texttt{openai/math}},
source revision \texttt{d8a83e95f2784780115951f4e26343f0de305676}.
The source links in Section~\ref{sec:input} are pinned to this revision.

\bibitem{OAab}
OpenAI,
\paper{The-Mumford-Tate-conjecture-for-abelian-varieties}{\emph{The Mumford--Tate conjecture for abelian varieties}},
December 2026, Corollary~9.3.

\bibitem{OAmon}
OpenAI,
\paper{Monodromy-and-algebraic-relations-among-periods}{\emph{Monodromy and algebraic relations among periods}},
December 2026, \S\S4--6.

\bibitem{OAzp}
OpenAI,
\paper{Effective-Zilber-Pink-for-mixed-Shimura-varieties}{\emph{Effective Zilber--Pink for mixed Shimura varieties}},
December 2026, Theorem~15.3.

\bibitem{SGA}
P. Deligne, \emph{Cohomologie \'etale} (SGA \(4\frac12\)),
Lecture Notes in Mathematics 569, Springer, 1977.

\bibitem{Serre}
J.-P. Serre, \emph{Topics in Galois Theory}, 2nd ed.,
Research Notes in Mathematics 1, A K Peters, 2008.

\bibitem{Wang}
H. Wang, \href{https://doi.org/10.5281/zenodo.25208331}{\emph{Mumford--Tate comparison and arithmetic monodromy}},
version 3, 15 December 2026. \wangref{5039-L5304}{Specialization and comparison},
source revision \texttt{03ebb15c538db8bf2e821806451ade4952b46f56}.
\end{thebibliography}
\end{document}